\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm,booktabs,mathtools,xcolor,hyperref,url}
\calclayout
\definecolor{ink}{rgb}{0.03,0.21,0.32}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
 pdftitle={How much entanglement can collective twirling hide?},pdfauthor={Jon McBee}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{corollary}[lemma]{Corollary}

\theoremstyle{definition}

\newcommand{\tr}{\operatorname{Tr}}

\newcommand{\ket}[1]{\lvert #1\rangle}

\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{\nolinkurl{arXiv:#1}}}
\title[Distances to separability after collective twirling]{How much entanglement can collective twirling hide?}
\author{Jon McBee}
\address{Independent Researcher, Coracle}
\email{jon@coracle.us}
\thanks{ORCID \href{https://orcid.org/0009-0000-7524-4470}{0009-0000-7524-4470}. Unrefereed preprint. OpenAI Codex assisted substantially with the mathematical arguments, drafting, and computational checks.}
\date{December 12, 2026}
\begin{document}

\newcommand{\one}{\mathbf 1}
\newcommand{\op}{\mathrm{op}}
\newcommand{\Ad}{\operatorname{Ad}}
\newcommand{\Tw}{\mathcal T}
\newcommand{\enc}{\mathcal E}
\newcommand{\rec}{\mathcal R}
\newcommand{\Spt}{\mathcal S}
\newcommand{\PPT}{\mathcal P}
\newcommand{\Dist}{\operatorname{dist}}
\newcommand{\projD}{\mathfrak D}
\newcommand{\Mix}{\operatorname{conv}}
\begin{abstract}
Append $M$ independent reference particles to $n$ qudits
and twirl all $n+M$ sites by the same unitary. We bound
the loss in trace distance to every class defined by an
allowed list of product partitions. In fixed local
dimension the optimal worst-case loss has order
$n^2/(M+n^2)$. Our upper bound uses a fixed product
reference and a deterministic recovery protocol measuring
only one site at a time. It holds simultaneously for
every grouping of the references and for mixtures of
states positive under specified partial transposes.
The lower bound holds even for classically correlated
separable references. Consequently every state admits
a finite Werner realization of its entire partial
separability profile in which the added sites can be
placed in arbitrary blocks, including singletons.
\end{abstract}
\maketitle

\section{An inequality for all partitions at once}

Fix $d,n\ge2$. For a state $\omega$ on $M$ extra
$d$-level sites write
\begin{equation}\label{eq:enc}
 \enc_\omega(X)=\int_{U(d)}
       U^{\otimes(n+M)}(X\otimes\omega)(U^*)^{\otimes(n+M)}\,dU
\end{equation}
with Haar probability measure. The output is a Werner
state for every input state. Let $L$ be any nonempty
list of partitions of the output sites. Write $L|_n$
for the list obtained by deleting the last $M$ sites
and discarding empty blocks. For any list $J$, write
$\Spt(J)$ for the convex hull of states product over
the blocks of one of its partitions. For a state $\rho$
and a compact set $K$ put
\[
             \Dist(\rho,K)=\tfrac12\min_{\sigma\in K}
                                             \norm{\rho-\sigma}_1.
\]
Define the loss
\[
 \Delta_J(\rho,\omega)=
 \Dist(\rho,\Spt(J|_n))-
       \Dist(\enc_\omega(\rho),\Spt(J)).
\]
Each reference site is an individual physical party.
In particular the list may assign the same reference
to different blocks in different terms.

\begin{theorem}\label{th:main}
Let $h=3d-2$ and $v=d^2+d-2$. For $M\ge h$ there is
a product of pure reference projectors with real
rational entries such that for all $\rho,L$,
\begin{equation}\label{eq:main}
         0\le\Delta_L(\rho,\omega)\le
            \min\left\{1,\frac{4 n^2 h v}{\lfloor M/h\rfloor}\right\}.
\end{equation}
The same reference obeys the same inequalities with
$\Spt$ replaced by the convex hull of states positive
under partial transpose on one of a list of specified
cuts. A trivial restricted cut means all states.
For $M<h$ the bound one holds for every product
reference.
\end{theorem}

\begin{theorem}\label{th:lower}
For any fully separable $\omega$ and any $M\ge0$ take
$\rho$ to be the projector onto
$(\ket{0}^{\otimes n}+\ket{1}^{\otimes n})/\sqrt2$.
For every nonempty $L$ whose restricted partitions
all have at least two blocks,
\begin{equation}\label{eq:lower}
            \Delta_L(\rho,\omega)
      \ \ge\ \frac{1-\exp(-n^2/(2M))}{2}
      \ \ge\ \frac{n^2}{4(M+n^2)}.
\end{equation}
At $M=0$ take the exponential to be zero. For $M<n$
the loss equals $1/2$. The same lower bound holds for mixtures of partial
transpose tests when every restricted cut is nontrivial.
\end{theorem}

Thus for each fixed $d$ the infimum over fully
separable references of the supremum loss over states
and lists is of order $n^2/(M+n^2)$. We do not claim
optimal constants or optimal dependence on $d$.

\subsection{Context}
Collective twirling may erase entanglement, an obstacle
in applying Werner-state methods to general states
\cite[Sec.~7.2]{HKMV}. Quantum reference frames for
transmission, recovery and entanglement detection are
well established \cite{BRST,Costa,Jennings,Yang}.
In particular Bartlett, Rudolph, Spekkens and Turner
\cite[Sec.~III]{BRST} give deterministic decoding by
measuring a reference token and reorienting the system.
Their effective rotation law has inversion symmetry.
Here we obtain this symmetry by drawing twice conditionally
on a record of separate one-site measurements.
Skotiniotis, D\"ur and Sekatski \cite{SDS} identified
the quadratic reference-size scale for distinguishing
macroscopic superpositions from their incoherent
mixtures. Our lower bound uses this same charge
separation, with an explicit finite inequality for
the distances to all the indicated convex sets of states.
The upper bound concerns a deterministic operation
that is local on every physical particle. For comparison,
the companion draft \cite{Frames} considers joint operations
on a datum and its reference sites. Here we allow arbitrary
placement of the references and control absolute errors
in operational distance.

\section{Learning the common rotation by local measurements}

\subsection{A short list of input directions}
Take the $h=3d-2$ projectors $P_j$ onto
\[
  e_i\quad(1\le i\le d),\qquad
         (e_i\pm e_d)/\sqrt2\quad(1\le i<d).
\]
The reference consists of $m=\lfloor M/h\rfloor$
copies of each, with arbitrary extra basis states.

\begin{lemma}\label{le:control}
For a unitary $W$ put
$\delta(W)=\min_{|z|=1}\norm{W-zI}_F^2$.
Then
\[
             \delta(W)\le2\sum_j \norm{W P_j W^*-P_j}_F^2 .
\]
\end{lemma}
\begin{proof}
Put $\ell(x)=1-|\ip{x}{Wx}|^2$ for unit $x$,
and $w_i=W_{ii}$. For $x_\pm=(e_i\pm e_d)/\sqrt2$
the two cross entries $\ip{x_-}{Wx_+}$ and
$\ip{x_+}{Wx_-}$ add to $w_i-w_d$. Their squared
moduli are bounded by $\ell(x_+)$ and $\ell(x_-)$,
respectively. Hence
\[
 \begin{split}
 \delta(W)/2&=d-|\tr W|\le d-|\tr W|^2/d\\
     &=\sum_i\ell(e_i)+\sum_i |w_i-\tr W/d|^2\\
     &\le\sum_i\ell(e_i)+\sum_{i<d}|w_i-w_d|^2
       \le 2\sum_{x}\ell(x).
 \end{split}
\]
The last sum runs over the reference directions and
each squared projector distance is $2\ell(x)$.
\end{proof}

\subsection{A finite measurement}
Choose a random rank-one projector $P$ by the following
law $\nu$. With probability $1/(d+1)$ choose a uniform
basis vector. Otherwise choose a vector with entries
$z_i/\sqrt d$ for independent uniform fourth roots
of unity $z_i$. For the swap operator $F$ one has
\begin{equation}\label{eq:design}
 \mathbb E_\nu P=I/d,\qquad
 \mathbb E_\nu(P\otimes P)=(I+F)/(d(d+1)).
\end{equation}
Indeed the flat vectors contribute when the two row
letters have the same multiset as the two column
letters. The basis vectors supply the extra copy when
all four indices coincide. Since $d\mathbb E_\nu P=I$,
the effects $d\nu(P)P$ form a measurement.
On outcome $P$ use the matrix estimate $B=(d+1)P-I$.
For a pure state $R$, \eqref{eq:design} gives
$\mathbb E B=R$ under the actual outcome law.
Furthermore
\[
        \mathbb E\norm{B-R}_F^2
            =\mathbb E\tr B^2-\tr R^2=d^2+d-2=v .
\]
All effects are Gaussian rational. Each reference site
is measured separately. For direction $j$ the mean of
its $m$ estimates has expected squared error $v/m$
at every rotation $U$.

\subsection{A second draw from the conditional law}

Let $Y$ be the full measurement record and draw a
unitary $V$ from the conditional law of $U$ given $Y$,
independently of $U$ conditional on $Y$. This is an
instruction to the decoder. Its prior is Haar and
the likelihood of the record is known from the
reference alone. On a zero probability record choose
any unitary. Communicate the correction and apply
$V^*$ to each unmeasured data site.

For $R_j(U)=UP_jU^*$, the conditional mean is the
least-squares estimator given $Y$. The two independent
draws have conditional squared difference twice the
conditional variance. Comparing with the sample means
above gives
\[
       \mathbb E\norm{R_j(U)-R_j(V)}_F^2\le 2v/m .
\]
Consequently $W=V^*U$ satisfies
\begin{equation}\label{eq:variance}
   \mathbb E\,\delta(W)\le4hv/m,\qquad
                     W\ \overset{\rm law}=\ W^* .
\end{equation}
The symmetry follows by interchanging the two draws.
It removes the first-order rotation error.

\section{From recovery to all distances}

For a unitary $W$ let $T_W$ denote conjugation by
$W^{\otimes n}$ on the data, allowing identity action
on an arbitrary extra system. We use the trace norm,
with induced operator norm on maps. For any unit
scalar $z$, telescoping the tensor factors gives
\[
        \norm{T_W-I}_{1\to1}
          \le2n\norm{W-zI}_{\op}
          \quad\Longrightarrow\quad
        \norm{T_W-I}_{1\to1}^2\le4n^2\delta(W).
\]
If $\rec$ is the recovery channel of the previous
section, then $\rec\enc_\omega=\mathbb E T_W$.
Using $T_W T_{W^*}=I$ and \eqref{eq:variance} gives
\begin{align*}
  \tfrac12\norm{\rec\enc_\omega-I}_{1\to1}
      &=\tfrac14\norm{\mathbb E (T_W-I)(I-T_{W^*})}_{1\to1}\\
      &\le n^2\mathbb E\,\delta(W)
       \le4n^2hv/m .
\end{align*}
The estimate is independent of the extra system, so
it also bounds half the diamond norm.

Both channels admit finite mixtures in place of Haar
integrals or conditional draws. For a fixed record,
the average correcting channel belongs to the convex
hull of a compact family in finite dimensions, so
finitely many corrections suffice. The same reasoning
applies to the encoding. This does not assert efficiency
of implementing the conditional draw. These averaged
channels also preserve Gaussian rationality. In
\eqref{eq:enc} the twirl is orthogonal projection onto
the span of tensor-factor permutations by Schur--Weyl duality.
A basis selected from those permutation matrices has an
invertible integer Gram matrix, whose inverse is rational.
For the recovery, the posterior channel numerator is a
Haar moment with each likelihood factor of the form
$\tr(E_i U P_i U^*)$ and the data correction given
by conjugation by $(U^*)^{\otimes n}$. These are
contractions of the same permutation projection on
the data and references, using its adjoint if necessary.
Indeed the entries of a balanced monomial with $r$
factors from $U$ and $r$ from $\bar U$ are entries of
the $r$-site twirl on matrix units. Each nonzero
normalizing probability is a rational contraction too.

\begin{proof}[Proof of Theorem~\ref{th:main}]
For a term product on a restricted partition take a
partition in the original list inducing it. Appending a
product reference and rotating each site preserves the
corresponding product structure. This also holds for
a fully separable reference by linearity. Therefore
$\enc_\omega$ takes $\Spt(L|_n)$ into $\Spt(L)$ and
trace distance contraction gives the first inequality.

The channel $\rec$ is local operations and classical
communication on the individual sites. On every
branch it maps a product on a physical partition to
a product on the restricted partition, allowing
renormalization and zero probability branches.
Thus $\rec$ takes $\Spt(L)$ into $\Spt(L|_n)$.
For any $\sigma\in\Spt(L)$ we obtain
\[
 \Dist(\rho,\Spt(L|_n))
     \le \tfrac12\norm{\rho-\rec\enc_\omega(\rho)}_1+
                 \tfrac12\norm{\enc_\omega(\rho)-\sigma}_1 .
\]
Minimize and apply the recovery bound. For a prescribed
transpose each branch preserves positivity by local
Kraus multiplication, with conjugation at transposed
sites. Appending separable references, mixing branches,
and deleting measured factors all preserve this
assertion. This proves the second version.
\end{proof}

\section{A lower bound for every separable reference}

\begin{proof}[Proof of Theorem~\ref{th:lower}]
Let $a=\ket0^{\otimes n}$, $b=\ket1^{\otimes n}$,
and $\rho_{\rm diag}=(aa^*+bb^*)/2$.
The input distance is exactly $1/2$. Indeed
$\rho_{\rm diag}$ attains this distance and the
two-outcome measurement with effect $\rho$ gives
the lower bound. Its reading on a product across
any nontrivial cut is at most $1/2$ by Schmidt
coefficients. For the corresponding partial transpose
test, the largest eigenvalue of the partially transposed
$\rho$ is also $1/2$.

The encoded diagonal state is fully separable. Thus
the output distance is bounded above by
$\tfrac12\norm{\enc_\omega(\rho-\rho_{\rm diag})}_1$.
First take a pure product reference $r$. Before
twirling we may average the common phase on letter
$1$ without changing the subsequent Haar average.
Write $r=\sum_j r_j$ with $r_j$ its orthogonal
component in the subspace with $j$ occurrences of
that letter, $p_j=\norm{r_j}^2$, extended by zero.
Under phase averaging the operator
$ab^*\otimes rr^*$ becomes
\[
             ab^*\otimes\sum_j r_{j+n}r_j^* .
\]
Only equal total occupations survive. The sum has
trace norm $\sum_j\sqrt{p_j p_{j+n}}=:A$, by orthogonal
initial and final spaces across the summands.
The adjoint term occupies the opposite off-diagonal
block. The distance after further twirling is at
most $A/2$.

If $M<n$, then $A=0$. For $M>0$ let $J$ have
law $p$. It is a sum of $M$ independent Bernoulli
variables with possibly different parameters $b_i$.
Cauchy--Schwarz applied with opposite exponential
weights gives, for $t\ge0$,
\begin{align*}
 A&\le e^{-nt/2}\sqrt{\mathbb E e^{-tJ}\,\mathbb E e^{tJ}}\\
   &=e^{-nt/2}\prod_i
     \sqrt{1+4b_i(1-b_i)\sinh^2(t/2)}\\
   &\le e^{-nt/2}\cosh(t/2)^M
    \le \exp(-nt/2+Mt^2/8).
\end{align*}
The last inequality follows by integrating
$\tanh x\le x$ for $x\ge0$. Taking $t=2n/M$
gives $A\le e^{-n^2/(2M)}$. The rational bound follows
from $e^s\ge1+s$ for $s\ge0$.
This proves the claimed loss for product references.
For a separable mixture use the trace norm triangle
inequality on the encoded difference for each product
component. One should apply the product
estimate before mixing, since conditional independence
is used to factor the exponential moments.
\end{proof}

When $M<n$ the coherence in the example disappears
completely. In any dimension
the same argument bounds the ability of an unrestricted
decoder to recover the two opposite GHZ signs. The
input trace distance is one and the output distance
is at most $A$ for a pure product reference, with
the same uniform bound for mixtures. At least one
sign must incur error at least $(1-A)/2$ with the
uniform upper bound substituted for $A$.

\section{Finite realization of an entire profile}

\begin{corollary}\label{cor:all}
Given any state $\rho$ on $n$ qudits, there is a finite
product reference such that for \emph{every} nonempty
list of partitions $L$ of the enlarged set,
\begin{equation}\label{eq:all}
             \enc_\omega(\rho)\in\Spt(L)
             \quad\Longleftrightarrow\quad
             \rho\in\Spt(L|_n).
\end{equation}
The analogous statements for all lists of cuts and
their partial transpose tests hold simultaneously.
The output can be made positive definite and interior
to every true test by the same small addition of white
noise while preserving every answer. Gaussian rational
input permits Gaussian rational output.
\end{corollary}
\begin{proof}
There are only finitely many restricted tests, independent
of $M$. If some tests fail, let $\eta$ be the smallest
positive input distance. Take
$m>4n^2hv/\eta$ and $M=hm$. Every false test remains
false by \eqref{eq:main}, and every true test remains
true by local preparation. In the absence of false tests
any reference of the stated type works. A physical white
fraction smaller than the guaranteed positive distance
does not change any failure. White noise is interior
to full separability, since local projectors onto basis
vectors and their two-coordinate real and imaginary
sums and differences span the Hermitian space and sum
to a positive multiple of the identity. Their tensor
products have the same properties. This proves the
claim, using a rational fraction when desired.
\end{proof}

The corollary also applies to states on unequal local
spaces, such as the examples considered in the companion
draft \cite{Classes}. Embed the smaller local spaces
isometrically into the largest one. Embedding
preserves product partitions, and local compression
reverses the embedding on supported inputs. The
added sites may be singletons or may occur in any
blocks, even in mixtures. Their presence changes
neither the admissible data partitions nor the allowed
mixtures. This is an existence conclusion for enlarged
systems. It does not assert universal realizability
on the original $n$ individual sites at a fixed
dimension.

\subsection{Transfer of observables}

Take $M\ge h$ and the reference of Theorem~\ref{th:main}.
Suppose a Hermitian observable $W$ has nonnegative reading on $\Spt(L|_n)$
and $\tr(\rho W)=-a<0$. The observable
$\Tw_{n+M}(\rec^* W)$, where $\Tw$ denotes common
unitary twirling and $\rec^*$ is the trace adjoint,
is Werner. It is nonnegative on $\Spt(L)$ and has
reading at most
\[
                  -a+2\norm W_{\op}\frac{4n^2hv}{m}
\]
on the encoded state. This follows from the same
locality and trace norm bound. It supplies a finite
choice of reference without knowing the input distance
optimum. The argument applies also to the cut tests.
For example, let $\rho$ be the GHZ projector in
Theorem~\ref{th:lower}. If every restricted partition
is nontrivial, $W=I/2-\rho$ is nonnegative in expectation
on $\Spt(L|_n)$ by the overlap bound in that proof.
It has operator norm $1/2$ and reading $-1/2$ on $\rho$.
Thus $m>8n^2hv$ suffices for the transferred observable
to give a strictly negative reading on the encoded state.

\end{document}